\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,enumitem}
\usepackage[left=28mm,right=28mm,top=25.5mm,bottom=26mm,headheight=15pt,headsep=7mm,footskip=13mm]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{link}{HTML}{18516A}
\usepackage[pdfencoding=auto,colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link]{hyperref}
\hypersetup{pdftitle={Fibonacci and Lucas bounds for minimal conflicts in substitution profiles},pdfauthor={Luca Pezzullo},pdfkeywords={minimal conflicts, directed graphs, Fibonacci numbers, Lucas numbers, Kleene logic},pdfsubject={Fibonacci and Lucas bounds for minimal conflicts}}
\fancypagestyle{opening}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=1.8em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\K}{\mathrm{K}_3}
\newcommand{\LP}{\mathrm{LP}}
\newcommand{\io}{\sqsubseteq}
\newcommand{\Pos}{\mathcal P}
\newcommand{\Neg}{\mathcal N}
\newcommand{\D}{D_\Gamma}
\newcommand{\op}[1]{\overline{#1}}
\newcommand{\I}{\mathrm{I}}
\newcommand{\II}{\mathrm{II}}
\newcommand{\cost}{K(\Gamma)}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\MI}{M_{\I}}
\newcommand{\MII}{M_{\II}}
\begin{document}
\thispagestyle{opening}
\begin{center}
{\LARGE\bfseries Fibonacci and Lucas bounds for minimal\\[2pt] conflicts in substitution profiles\par}
\vspace{11pt}
{\large Luca Pezzullo\par}
\vspace{3pt}
University of Padova, Italy\\
\href{mailto:luca.pezzullo@unipd.it}{\texttt{luca.pezzullo@unipd.it}}\\[3pt]
December 22, 2026
\end{center}
\vspace{3pt}
{\small\noindent\textit{Preface on the use of AI.} This work was developed with extensive use of OpenAI ChatGPT. The models contributed to the extremal constructions and recurrences, the development and internal checking of the proofs, and the drafting, translation and revision of the manuscript. They also helped design, implement and run programs for finite checks.\par}
\medskip
\begin{quotation}\small
\noindent\textbf{Abstract.} A substitution profile compares local Boolean choices across valuations. We determine the largest number of indispensable requests in a minimal conflict for an acyclic signed dependency graph, and the corresponding number of exceptional requests when recurrent clauses are binary and jointly compatible. At unrestricted width the two maxima on $b\ge3$ indices are the Fibonacci number $F_{b+2}$ and the Lucas number $L_b$. We give an exact recurrence at every clause width, characterize all maximizing families by their supports and signs, and determine their minimum cardinalities. The proof realizes every optimal derivation tree by a profile whose comparisons on each index form a matching. These profiles arise from interderivable substitutions in both strong Kleene logic and the Logic of Paradox.
\end{quotation}
{\small\noindent\textit{2020 Mathematics Subject Classification.} Primary 05C35. Secondary 05C20, 11B39, 03B50.\par
\par}

\section{Minimal conflicts and their cost}

How many local requirements can be indispensable for a failure of simultaneous substitution? Even when the vocabulary of each replacement is prescribed, different valuations may agree or refine one another on that vocabulary. The resulting comparisons make it possible for a collection of individually feasible requirements to fail jointly. We measure the largest such irreducible obstruction for a given family of local response functions.

\paragraph{Profiles.}
Fix a nonempty family $\Gamma$ of nonconstant monotone Boolean functions on $b$ named indices, with inessential indices allowed. A profile is a finite poset $(W,\io)$, preorders $R_i$ extending $\io$, and labels $g_v\in\Gamma$ with $g_v\le g_w$ pointwise if $v\io w$. Assign bits $a_i(v)$ with $a_i(v)\le a_i(w)$ whenever $vR_iw$. A positive request at $v$ requires $g_v(a(v))=1$, a negative one requires zero. A set of requests is compatible if no positive lies below a negative. This is precisely extendibility to a full choice of signs with positive set an upset. A \emph{minimal conflict} is a compatible infeasible set whose every proper subset is feasible, keeping the comparisons fixed.

Let $\Pos(g)$ be the minimal sets of inputs whose being zero forces zero, and $\Neg(g)$ the minimal sets whose being one forces one. Positive requests impose all positive clauses on $\Pos(g)$, negative requests all negative clauses on $\Neg(g)$. Indeed, a violating vector contains a minimal certificate of the opposite output. The width is the largest size in either list. For each distinct pair $x,y$ of signed literals in a clause put $\op x\to y$ and $\op y\to x$ in a digraph $\D$ on $\pm1,\ldots,\pm b$, with bar reversing the sign. Write $[x]$ for the strongly connected component of $x$. A pair is recurrent when $[\op x]=[y]$, equivalently $[\op y]=[x]$.

Write $e(g,s)=0$ if some clause of sign $s$ from $g$ contains a recurrent pair, and $e(g,s)=1$ otherwise. We work in two classes.
\begin{description}[leftmargin=2em]
\item[I.] The graph is acyclic.
\item[II.] There is a cycle, no clause of size at least three has a recurrent pair, and there are no $g\le h$ in $\Gamma$ with $e(g,+)=e(h,-)=0$, even for $g=h$.
\end{description}
The last condition ensures that all weight-zero signs are jointly compatible in any profile. Define $\cost$ as the maximum, over profiles and minimal conflicts, of the sum of the request weights $e(g_v,s_v)$. Thus I counts all requests. In II we count the exceptions to the jointly compatible signs. In both classes a single sign activates its whole list of clauses.

\begin{theorem}\label{main}
Let $b,k\ge2$ and restrict widths to at most $k$. With $q=k-1$ put
\[
 a_i=0\ (i\le0),\qquad a_i=1+\sum_{h=1}^q a_{i-2h+1}\quad(i\ge1).
\]
The two maxima of $\cost$ are
\[
                  \MI=a_b+a_{b-1},\qquad \MII=a_b+a_{b-2}.
\]
At unrestricted width and $b\ge3$ these are $F_{b+2}$ and $L_b$ respectively, with $F_0=0,F_1=1$, $F_{i+2}=F_{i+1}+F_i$ and $L_i=F_{i-1}+F_{i+1}$. For $b=2$ the two values are $3$ and $2$. For $k=2$ they are $2b-1$ and $2b-2$.
\end{theorem}

For example, on six indices unrestricted width gives $21$ and $18$, whereas width two gives $11$ and $10$. Theorems~\ref{support} and~\ref{few} give the equality cases and the minimum numbers of functions. We distinguish the cost from family size throughout.

\paragraph{Context.}
The signed dependencies are related to the graph used to study binary aggregation \cite{dokow,agg}, here applied to both Boolean level sets. Critical obstructions in constraint satisfaction \cite{larose} and path duality \cite{dalmau} provide related notions of small witnesses. Here minimality concerns deletion of a request with all the comparisons retained. We count a signed request once even when several of its clauses are used. The functions underlying equality will be a constrained form of nested canalizing functions \cite{he}. The computational classification motivating these two classes is treated in \cite{logic}. A separate work \cite{spectra} studies the costs below the maximum. All proofs needed for the maxima are given here.

\section{A tree formula for a fixed family}

Call a recurrent binary a \emph{transfer}. All other clauses are ordinary, even if supplied by a sign of weight zero. The opposite map on components is an order-reversing involution. Repeatedly remove a non-self-opposite source and its opposite sink, leaving self-opposite components to the end. A self-opposite source is isolated, so this gives a topological order
\[
         A_1,\ldots,A_r,\ Z_1,\ldots,Z_h,\ \op A_r,\ldots,\op A_1 .
\]
Call the three parts early, central and late. An early block contains one type per index used in it, and is either a singleton or mixed, having both signs. A centre needs at least three indices, since on two indices a walk alternates both sign and index. In an ordinary clause at most one literal is early or central. Two would give a backwards edge, an edge between distinct centres or a recurrent pair. For a head $x$ in $A_i$, all other literals are late with opposites in strictly earlier blocks.

\enlargethispage{1.35\baselineskip}
\begin{proposition}\label{tree}
In topological order compute, with empty maximum $-\infty$,
\[
 D(A)=\max_{\substack{C\ {\rm ordinary\ from}\ (g,s)\\ x\in C,\ [x]=A}}
 \left(e(g,s)+\sum_{y\in C\setminus\{x\}}D([\op y])\right).
\]
Then $\cost=\max\bigl(\{0\}\cup\{D(A)+D(\op A): A\text{ a component}\}\bigr)$.
\end{proposition}
\begin{proof}
Propagate units, including the permanent implications. If opposites are derived, expand the reasons into two trees in order of derivation. A permanent step preserves type and a transfer preserves component at zero cost. Each other premise strictly precedes the head component. Every indispensable request must occur, so the two tree weights dominate the cost, even if an occurrence has been duplicated.

If propagation stops consistently, set all free late literals true. This respects residual noncentral comparisons and transfers. Every remaining ordinary clause has at least two free literals and therefore a late literal. The only possible obstruction is an inconsistent system of intact central comparisons and transfers. Those clauses alone were already inconsistent. By minimality all requests in this case have weight zero.

Conversely, expand finite maximizing choices for $A,\op A$, always using separate copies. A child must supply the complement of the literal it serves. Transport the chosen head within its component to this exact type by an internal directed path. Every edge of the path comes from a transfer, by the restriction on long clauses. Join the two top heads in the same way, using independent copies even if $A=\op A$. We have a tree whose vertices are clauses and whose edges pair up all their literals, each with its opposite.

Give every vertex a distinct point in a discrete global order, with the full request supplying its clause. For each edge impose the comparison in its index from the positive endpoint to the negative endpoint. The edges of one index form a matching, so adjoining identities gives a preorder. An edge can make at most one endpoint literal true. With $n-1$ edges for $n$ clauses, some request must fail. After deleting a request, have every other vertex select its edge towards the deleted vertex. Set both bits on each edge equal and favourable to the selecting vertex. At every remaining point set all off-clause bits favourably. One true clause literal now suffices for the full request by minimality of the support. This proves minimality and attains the sum. A conflict always exists, for instance on two incomparable copies of one label identified in all projections and given opposite signs.
\end{proof}

\begin{example}
Let $g=x\wedge(y\vee z)$ and $h=y\wedge z$. The pair $yz$ is recurrent in both signs. The positive unit $x$ of $g$ has weight zero. Adding the projection $x$ supplies it at weight one. Proposition~\ref{tree} gives costs $2$ and $4$, with exactly the same dependency graph. Indeed the mixed block can use a paid unit from $h$ or a paid binary from $g$ fed by $x$. Its opposite can use the other binary with the same input.
\end{example}

\section{The maximum allowed by a block order}

Suppress transfer nodes of the tree. Each remaining link joins occurrences in opposite components. With $n$ ordinary nodes and $c$ central links, there are $n-1+c$ early or central incidences, at most $n$. Thus either a unique all-late node is the root, or one central edge splits the tree into two central roots. In both cases each other node offers its early head towards the root. Block numbers strictly decrease towards the leaves. Conversely any such diagram using available clauses unfolds to a tree by the transport argument.

For a decreasing list $X$ padded by zeros, let $S_h(X)$ sum its first $h$ entries, with $S_0=0$. Keep lists $X,Y$ of early positive and negative capacities. Start empty. Before each block compute
\[
 P=1+S_q(Y),\quad N=1+S_q(X),\quad U=\max(P,N).
\]
A positive singleton adds $P$ to $X$, a negative one adds $N$ to $Y$. A mixed block with $p$ positive and $n$ negative types adds $p$ and $n$ copies of $U$ simultaneously to the respective lists. We call $(1,1)$ a double.

\begin{lemma}\label{order}
The sharp capacity of a prescribed order is
\[
 V=\begin{cases}
 1+\max\{S_k(X),S_k(Y)\} &\text{without centres},\\
 2(1+\max\{S_q(X),S_q(Y)\}) &\text{with a centre}.
 \end{cases}
\]
\end{lemma}
\begin{proof}
An early or central head has room for $q$ children of opposite sign on different indices. In a mixed block one best head serves all types through transfers. An all-late root has room for $k$. A central closure dominates an all-late root since $S_k\le 2S_q$.

Supply every chosen positive clause by the disjunction of its variables, every negative one by their conjunction. The opposite sign gives only units. In each mixed block add both binary operations on all pairs across its two sides, and in a centre on all pairs. These connect the required components, with a triangle connecting opposite types in a centre. Every other dependency is strict in the order. The chosen ordinary clauses have weight one and no binary disjunction implies a binary conjunction on distinct indices. Thus the construction belongs to the required class and attains the bound.
\end{proof}

\paragraph{Reducing mixed blocks.}
For a maximum with a cycle we can reduce to one double. Split off any surplus index after the residual mixed block as a singleton of its own sign. It then gains at least one since the opposite list contains $U$. Replace a redundant double by opposite singletons starting on the side receiving the larger possible weight. The first gets $U$, the next at least $U+1$. Later capacities cannot decrease. A centre can be replaced, after the early blocks, by a terminal double on two indices, retaining at least $2U$ by using one copy below a final root together with the best $q$ earlier entries. Remaining centres can be discarded. These reductions prove the upper bound once the one-double maximum is known to increase with the index budget. For equality a strictly improved index either occurs in an optimal unfolding, giving a strict improvement, or can be dropped, retaining a cycle and the old cost on fewer indices. Thus, by the strict growth proved below, equality also requires the reduced form.

\section{Alternation and the loss caused by a cycle}

Dominance will mean comparison of all partial sums through $k$ on both lists after aligning the sides. Insertion is monotone since $S_h(X\cup\{v\})=\max\{S_h(X),v+S_{h-1}(X)\}$. Suppose $X_1\ge Y_1\ge X_2\ge Y_2\ge\cdots$. At a singleton insert $w=1+S_q(X)$ in $Y$ and realign to $((w,Y),X)$. This preserves interlacing. The alternative puts $v=1+S_q(Y)$ in $X$. Every new entry is at least the previous largest on its own side, by monotonicity of the opposite list and simultaneous insertion at doubles. For $1\le h\le k$ the difference on the updated side is
\begin{equation}\label{partial}
 w+S_{h-1}(Y)-v-S_{h-1}(X)=\sum_{a=h}^q(X_a-Y_a)\ge0.
\end{equation}
The other side is dominated by $X$. A double inserts $w$ in both lists, preserving their alignment. Induction therefore proves optimality of alternating singleton signs, ignoring the double. For a final singleton the result is $2+S_q(X)+S_q(Y)$ with either sign, since the updated side wins. Its type and opposite are adjacent in the symmetric order and no edge directly joins them. We normalize its sign to continue alternation.

For singletons alone the entries are $a_i$, and the root reads the last parity, giving $1+\sum_{h=0}^q a_{b-2h}=a_b+a_{b-1}$. Set $d_i=a_{i+1}-a_i$ for $i\ge0$, zero for $i<0$. Then $d_0=1$ and $d_i=\sum_{h=1}^q d_{i-2h+1}$ for $i\ge1$.

Insert a double after $j$ singletons and let $t=b-j-2$. In the two consecutive positions $j+1,j+2$ insert $a_{j+1}$ twice, the second time on the formerly dominant side. The two sides remain interlaced, with position $j+2$ on the dominant side, so the usual recurrence resumes at $j+3$. The deficit at $j+2$ is $d_{j+1}$, propagated at distance $i$ with multiplier $d_i$ by linearity. Thus the deficit from $\MI$ is
\begin{equation}\label{loss}
             d_{j+1}E_t,\qquad
 E_t=\sum_{h=0}^{q}d_{t-2h}=d_{t+1}+d_{t-2q}.
\end{equation}

\begin{lemma}\label{product}
For $n,t\ge1$, $d_{n+t-1}\le d_n d_{t+1}$. For $q,t\ge2$ equality holds exactly at $n=2$.
\end{lemma}
\begin{proof}
For $q=1$ all nonnegative terms are one. Otherwise $d_0=d_1=d_2=1$ and the sequence increases strictly from $d_3$ on. Subtracting recurrences two positions apart gives $d_i=d_{i-1}+d_{i-2}-d_{i-2q-1}$ for $i\ge3$, so $d_i=F_i$ for $1\le i\le2q$. For $t=1$ the result is immediate. For $t\ge2$ use monotonicity at $n=1$. At $2\le n\le2q$ iteration gives
\[
 d_{n+t-1}\le F_{n-1}d_{t+1}+F_{n-2}d_t\le F_n d_{t+1},
\]
strict for $n\ge3$. At $n>2q$ expand $d_n$ and $d_{n+t-1}$ by the odd steps and apply induction. The first smaller index is at least four, giving strictness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
For $t\ge1$ the loss in \eqref{loss} is at least $d_{b-2}$ with equality at $t=1$. For $t=0$ it is $d_{b-1}$, also equal at $b=2$. This gives $\MII=\MI-d_{b-2}$ as claimed, strictly increasing in $b$, which completes the block reduction. At unrestricted width $a_i=F_{i+1}$ for $1\le i\le b$ by summing alternate terms. This gives the stated formulas for $b\ge3$. At $b=2$ use $a_0=0$ in II to obtain $2$. For $q=1$ one has $a_i=i$ for $i\ge1$.
\end{proof}

\begin{remark}[Comparison with path counts and Stern rows]
Golumbic and Perl \cite{gol} study the number of paths between two distinguished vertices for a given edge and vertex budget. Here paths may stop at any head, with allowed steps constrained by signs and clause width. In unrestricted class I the two list sums increased by one start at $(1,1)$ and each singleton replaces one coordinate by their sum. These are precisely adjacent pairs in successive rows of Stern's diatomic array, obtained by inserting neighbouring sums. Thus the numerical Fibonacci maximum in this specialization is classical \cite{lansing,paulin}. The conflict realization, the two width bounds and the equality conditions for supplying functions require the extra structure above.
\end{remark}

\begin{proposition}\label{rigid}
All optimal orders are alternating after normalization. In II the only mixed block is a double after $j$ singletons, where
\[
 J(b,k)=\begin{cases}
 \{0\}&b=2,\\
 \{0,1\}&b=3,\\
 \{b-3,b-2\}& b\ge4,\ k=2,\\
 \{1,b-3\}& b\ge4,\ k\ge3,\ b\le2k,\\
 \{b-3\}& b\ge4,\ k\ge3,\ b>2k .
 \end{cases}
\]
\end{proposition}
\begin{proof}
For $q=1$, $E_t=1$ precisely at $t=0,1$. For $q\ge2$ and $t\ge2$, equality requires $j+1=2$ and $t<2q$ by Lemma~\ref{product} and \eqref{loss}. The terminal double works only at $b=2,3$ for these widths. This gives the list.

For $q\ge2$ compare the actual partial sums with the alternating ones, aligning the updated list with the first after each singleton, and preserving alignment at the double. Equality at a final singleton requires both preceding $S_q$ sums exact. Work backwards. If exact sums of orders $q$ and $r\in\{q-1,q\}$ are required after a singleton, updating the wrong side leaves $Y$ instead of $X$ as the bound for the unchanged list. This is impossible when $X_1>Y_1$. With the correct choice, exactness of $w+S_{q-1}(Y)$ requires preceding sums $S_q(X),S_{q-1}(Y)$ exact. This propagates to the first free sign.

If just one singleton follows a double, both sums of order $q$ immediately after the double must be exact. The common entry and both preceding sums of order $q-1$ must then be exact. A nonempty prefix has $X_1>Y_1$ in the ideal lists, forcing $S_q(X)$ exact too. If at least two singletons follow, then $j=1$ and the lists just after the double are $(2,1)$ and $(2,0)$. A wrong choice at the next step loses on the unchanged list when $r\ge2$, and for $r=1,q=2$ it loses in \eqref{partial} at $h=2$. An optimal terminal double here has at most one preceding singleton.

For $q=1$ the largest entry in a singleton prefix equals the length of its longest alternating subsequence, by induction. Before the final singleton in I the ordered maxima are at most $b-1,b-2$, both needed. In II, if $L$ is the prefix maximum (zero for the empty prefix), the final value is $2+2L$ for a terminal double and $4+2L$ for one followed by a singleton. Either requires $L=j$.
\end{proof}

\section{Exactly which families attain the bound?}

Use an optimal normalized order. In II denote the early types of the double by $p,p'$, where $p$ has the next alternating sign $s$ and $p'$ has sign $-s$. With an empty prefix choose the orientation so that the next singleton, if present, has sign $s$. We use types also to name their underlying indices.

A \emph{word} keeps any nonempty subsequence of the order, allowing either ordering of the two special indices when both are kept. Read it from the right, with an unmodified last variable and with $\wedge$ at a positive position and $\vee$ at a negative one. If both special indices occur, let $\rho$ be the sign of the second, and require every retained prefix sign to equal $\rho$. Otherwise put $\rho=\varnothing$. Before the last position there may be at most $q$ occurrences of either sign.

\begin{lemma}\label{word}
Every function in a family with this order is given by such a word. At a position of sign $a$ its clause of sign $a$ consists of that index and all previous indices of sign $-a$. There is one extra clause of sign opposite to the last, on all indices of the last sign. In II the sign of the transfer, if present, is exactly $\rho$.
\end{lemma}
\begin{proof}
Prepending a meet adds a positive unit and extends every negative clause by that index. Joining is dual. This proves the lists, including their width condition by considering the last position and the extra clause.

Delete inessential indices. The first used positive singleton must have a positive unit, since any other member of that clause would need an earlier block. It factors as a meet, or is a projection. The negative case is dual. Stripping the factor retains only pairs already present. The same applies if just one special index is used.

When both $+u,-v$ remain in the first block, one sign has no recurrent pair in the original function by the comparison condition with itself. Say this is the positive sign. Then $u$ gives a positive unit, so every minimal true support contains $u$. One contains $v$ by essentiality, and it must be exactly $\{u,v\}$ since the pair is recurrent. Thus the remainder is $x_u\wedge(x_v\vee f)$, or $x_u\wedge x_v$ if there is no tail. Indeed the remaining minimal true supports avoid $v$ and contain $u$. The dual alternative reverses the order. Reinstating an earlier factor of sign different from the transfer would lengthen that pair, which is forbidden. This proves the assertion, including for functions unused by an optimal tree.
\end{proof}

Prescribe one head for each singleton and also $p$ for the double. Its required support consists of its index and the last $q$ opposite-sign early indices in strictly preceding blocks, or all if fewer. The root requires the last $k$ indices of the final singleton's sign, or of the sign of $p'$ when the double is terminal, and its clause has the opposite sign. Take all available indices when fewer than $k$ occur.

\newpage
\begin{theorem}\label{support}
A family is extremal precisely when, for a common normalized optimal order, all its functions are admissible words and the following hold.
\begin{enumerate}
\item For every required support $C$ of sign $a$ there is a function $g$ with $C\subseteq\supp g$ and $\rho(g)\ne a$.
\item In II both values $\rho=+$ and $\rho=-$ occur.
\end{enumerate}
Necessity holds in every normalized order obtained from an extremal family.
\end{theorem}
\begin{proof}
Capacities on each side in the normalized optimum strictly increase, so the top entries are forced. The final singleton gives the winning side, and in a terminal double the preceding dominant side wins, up to the empty-prefix tie. At a double with a prefix the best head is $p$. With no prefix both transfers together already provide the paid unit for $p$, by Lemma~\ref{word}. Every prescribed head reaches the preceding block when there is one, and the root reaches the final block. Thus equality forces all prescribed clauses at weight one. Strong connectivity of the double needs both transfer signs. This gives necessity.

Conversely, an included support supplies the exact clause by the word lists. Any additional earlier opposite index would either exceed width or have been included already. For $p$, the restriction on $\rho$ places it first if both special indices occur. For the last singleton the required root is the extra final clause. For a terminal double the restriction similarly puts $p'$ last. The transfer signs give the double and all other edges respect the strict order. To rule out forbidden comparisons set the prefix positives to one and negatives to zero, neutralizing them. Set the positive special index to zero and the negative one to one. Every word with $\rho=+$ now gives one and every word with $\rho=-$ gives zero. Hence the family is in the stated class, and the prescribed clauses build the optimal tree.
\end{proof}

\section{Minimum numbers of functions}

\begin{theorem}\label{few}
Put $\mu(n,k)=\max\{1,\lfloor n/2\rfloor-q+1\}$ for $n\ge1$. The least size of an extremal family is $\mu(b,k)$ in I. In II it is two for $b=2,3$ and $2+\mu(b-2,k)$ for $b\ge4$.
\end{theorem}
\begin{proof}
Two distinct clauses of one sign and full size $k$ in a single word share exactly $q$ indices. Indeed they must use all $q$ positions of the opposite sign preceding the last letter, including when one is the extra final clause.

On $n$ alternating singleton positions, heads from $2q$ on have full size. Among them the heads of the final sign number $\lfloor n/2\rfloor-q+1$ when $n\ge2q$, and any two share at most $q-1$ indices, since the windows of opposite predecessors shift. Thus even the heads alone require $\mu(n,k)$ functions. Use consecutive windows of length $2q+1$ ending at $2q+1,2q+3,\ldots$ strictly before $n$, then at $n$, truncating on the left as needed. The first covers its heads, each further window covers the last two new positions when two are needed, and the final one covers the root. This proves I.

In II the two transfer words must be distinct. Neither can pay for a prefix head, since every retained prefix sign equals $\rho$. Suppose first $j=b-3$ and let $z$ be the final singleton. Count the full heads of sign $s$ on the $b-2$ positions ending at $p$. If there are any, $z$ is also full and shares at most $q-1$ indices with each, since it requires $p'$. The word with $\rho=s$ pays for none of these. This requires at least $\mu(b-2,k)+2$ words. If none are full and the prefix is nonempty the two transfers and a prefix word suffice for the lower bound. For the construction add to the windows ending at $p$ the words
\[
                      U_{-s}\ p\ p'\ z,\qquad U_s\ p'\ p\ z ,
\]
where $U_a$ lists the last at most $q-1$ prefix letters of sign $a$. They pay for $z$ and the root respectively. With $b=3,j=0$ these two alone suffice.

For a terminal double with nonempty prefix use the lower bound on prefix heads alone, since a single final special letter can be dropped from a nontransfer word without changing its prefix head clauses. Add $x_j\,p\,p'$ and $p'\,p$ to the prefix windows, where $x_j$ is its last letter. Here $q=1$ or $j=1$. At $b=3$ this construction uses three words, and the other position already gives two. For $b=2$ use meet and join.

Finally consider $j=1$ with $t=b-3\ge2$. The prefix letter $x$ requires a third word. This suffices for the global lower bound since $b\le2k$ and $\mu(b-2,k)=1$. For $b<2k$ use the three words
\[
                      x,\qquad x\,p\,p'\,Z,\qquad p'\,p\,Z,
 \qquad Z=z_1\cdots z_t .
\]
For $b=2k$ the position $j=b-3$ still attains the global minimum. In fact $j=1$ then requires four. In a hypothetical triple only the nontransfer word can pay for $x$. It cannot pay for $z_t$, since it would need $x,p'$ and all $q-1$ even suffix letters before $z_t$, of the same sign. The word with $\rho=-s$ must pay for $z_t$ and omit $x$. Now $p$ and $z_{t-2}$ both require $x$, one with $p$ and one with $p'$, impossible for the nontransfer word. Four suffice by ending the second displayed word at $z_{t-2}$ and adding $p'\,z_2\,z_4\cdots z_{t-1}\,z_t$. The third pays for the root and all suffix heads of sign $-s$. Each word respects the width condition.
\end{proof}

\section{Realization in the two logics}

For completeness, take $0,u,1$ with $u=1/2$, minimum, maximum, $1-x$ and Boolean constants. In information order $u$ lies below the incomparable Boolean values. Designation is $\{1\}$ in $\K$ and $\{u,1\}$ in $\LP$. Interderivable terms have identical designation sets. For comparison with the ternary representation literature see \cite{hazard}.

For a valuation $v$ let $m_v$ conjoin its determined literals, $D_A=\bigvee_{v\in A}m_v$ and $M_Y=\bigvee_{x\in Y}(x\wedge\neg x)$. Empty meets and joins are one and zero. Given disjoint information upsets $T,Z$ covering the total valuations, $(D_T\vee M_Y)\wedge\neg D_Z$ realizes them as ones and zeros. Opposite regions have no common refinement and the value elsewhere is $u$. Thus in $\K$, fixing the ones of $t$ leaves a choice between $t\vee M_Y$ and $D_{t^{-1}(1)}$, the latter chosen on an upset of projections. Any such choice works and every replacement is obtained by taking its zero set as the upset. At an active valuation information monotonicity of the context makes the upper-output indicator a monotone Boolean function of these choices. It persists under refinement. The preorders are exactly comparisons of projections, and a consistent partial choice extends by upward closure.

To realize a tree, encode the predecessors of a point in $R_i$ by a private coordinate block with $1$ for membership and $u$ for nonmembership. Inclusion is precisely the required comparison. Give each point a distinct total external marker and include common atoms $p,d$ valued $0,u$ in every vocabulary. Use reference $p$ at each index. With $X$ all atoms, the context is
\[
 M_X\vee\bigvee_{v\in W}\left(m_v\wedge
   \left(\bigvee_{a:v(a)=u}(a\vee\neg a)\ \vee\ g_v(\neg z_1,\ldots,\neg z_b)\right)\right).
\]
Here $g_v$ uses positive connectives. At the selected point the arguments read bits on $\{u,1\}$. Other markers are false. Proper refinements saturate the inner guard, and $M_X$ absorbs terms bounded by $u$ on partial valuations. On totals $d$ is determined. Exactly the desired points are active, both for full values and for designation. Negating the references and replacements and using $\neg C(\neg\boldsymbol z)$ gives the same construction in $\LP$. Thus the maxima survive the restriction to actual substitution problems.

\end{document}